\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{17,66,111}
\usepackage[colorlinks,allcolors=inkblue,bookmarksnumbered,
  pdftitle={Larger corner-free sets from random lattices},
  pdfauthor={Eric Naslund},
  pdfsubject={Torus lifting, corners and Shannon capacity}]{hyperref}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{toruscor}{Corollary}
\newtheorem{conj}{Conjecture}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{problem}[thm]{Question}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\rc}{r_{\angle}}
\newcommand{\csum}{c_{\T,\angle}^{\mathrm{sum}}}
\newcommand{\ctorus}{c_{\T,\angle}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rep}[1]{\{#1\}}
\newcommand{\lb}{\log_2}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\covol}{covol}

\title{Larger corner-free sets from random lattices}
\author{Eric Naslund}
\email{naslund.math@gmail.com}
\date{}

\begin{document}
\begin{abstract}
Choose a representative $s(x)\in\R^d$ for each point of $\T^d$.
For independent uniform $x,y$, how often can $s(x)+s(y)=s(x+y)$?
We prove that the supremum of the $d$th root of this probability
over all dimensions and measurable choices is $\sqrt3/2$.
Rearrangement gives the upper bound and random lattices give the
lower bound. Thus the corners torus constant, which only requires
complete corners to lift, satisfies $\ctorus\ge\sqrt3/2$.
From this torus constant bound, we obtain corner-free subsets of
$[N]^2$ of size $\gg N^2(\lb N)^{1/4}2^{-2\sqrt{\lb(4/3)\lb N}}$
and a bound for every finite abelian group. Dylan Strijker independently
obtained the same grid exponent. Our lattice construction improves
his bound by a factor of $\sqrt{\lb N}$.
Additionally, for every prime $p$ we obtain a lower bound for the
Shannon capacity of corners over $\F_p$ that strictly exceeds
$(\sqrt3/2)p^2$. All results are formalized in Lean~4.
\end{abstract}
\maketitle

\noindent\textbf{AI statement.}
ChatGPT Sol 5.6 carried out the work and wrote most of this note.
The note was then re-edited with Astra 6.3.

\section{Introduction and main results}\label{sec:intro}

A \emph{corner} in an abelian group $G$ consists of the three points
\[
 P=(x,y),\qquad Q=(x+h,y),\qquad R=(x,y+h),\qquad h\ne0.
\]
For finite $G$ let $\rc(G)$ be the largest size of a corner-free
subset of $G^2$. Write $\rc(N)$ for the corresponding maximum in
$[N]^2=\{1,\ldots,N\}^2$, allowing integer steps of either sign.
For a prime $p$ the Shannon capacity of the corner relation
\cite{christandl2022degenerations} is
\[
 \Theta_\angle(p)=\Theta(\mathrm{Corners}_p)
   =\lim_{n\to\infty}\rc(\F_p^n)^{1/n}
   =\sup_{n\ge1}\rc(\F_p^n)^{1/n}.
\]
The limit exists by Fekete's lemma since products preserve corner-freeness.

Write $\T=\R/\Z$ and let $\rep{t}\in[0,1)^d$ represent $t\in\T^d$.
We use Haar probability $\mu$ and, as for three-term progressions
\cite{naslund2027torus}, a single integer dilation $q\ge1$ on each set.

\begin{defn}[Torus constants for corners]\label{def:sum}
For $d\ge1$, let $w_d$ be the supremum of $\mu(S)$ over measurable
$S\subseteq(\T^d)^2$ for which there is a $q$ such that for all $x,y,h\in\T^d$,
\begin{equation*}\label{eq:corner-lift}
 P,Q,R\in S\quad\Longrightarrow\quad
 \rep{q(x+h)}-\rep{qx}=\rep{q(y+h)}-\rep{qy}
 \quad\text{in }\R^d.                                      \tag{L}
\end{equation*}
The \emph{corners torus constant} is
\begin{equation}\label{eq:torus-constant}
 \ctorus=\sup_{d\ge1} w_d^{1/d}.
\end{equation}

A \emph{lift} of $q$ is a bounded measurable map $s:\T^d\to\R^d$
with $s(t)\equiv qt\pmod{\Z^d}$. Let $v_d$ be the supremum of
$\mu(S)$ over measurable $S\subseteq(\T^d)^2$ for which some $q$
and three lifts $a,b,c$ of $q$ satisfy
\begin{equation*}\label{eq:sum-lift}
 a(x)+b(y)=c(x+y)\quad\text{in }\R^d
 \qquad\text{for every }(x,y)\in S.                        \tag{S}
\end{equation*}
The \emph{sum-lifting torus constant} is
\begin{equation}\label{eq:sum-constant}
 \csum=\sup_{d\ge1} v_d^{1/d}.
\end{equation}
\end{defn}

Condition \eqref{eq:corner-lift} tests only complete corners.
Under \eqref{eq:sum-lift}, $Q,R\in S$ must have the same lifted
sum $c(x+y+h)$ even if $P\notin S$.

\newpage
\begin{thm}[Lifting sums and lifting corners]\label{thm:ball-ceiling-main}
The sum-lifting constant in \eqref{eq:sum-constant} satisfies
\[
 \csum=\lim_{d\to\infty}v_d^{1/d}=\frac{\sqrt3}{2},
\]
even with $q=1$ and $a=b=c$ in \eqref{eq:sum-lift}.
Allowing arbitrary lifts of $q$ in \eqref{eq:corner-lift} leaves
$\ctorus$ unchanged. Subtracting the identities in \eqref{eq:sum-lift}
for $Q$ and $R$ gives \eqref{eq:corner-lift} with lifts $a,b$, and hence
\[
 \ctorus=\lim_{d\to\infty}w_d^{1/d}\ge\frac{\sqrt3}{2}.
\]
\end{thm}

The centred cube $[-1/2,1/2)^d$ gives a common lift satisfying
\eqref{eq:sum-lift} with probability $(3/4)^d$. Random lattice domains
raise the rate to $\sqrt3/2$. Rearrangement proves optimality for
\eqref{eq:sum-lift}. Whether $\ctorus=\sqrt3/2$ remains open.

\begin{thm}[Grids and finite abelian groups]\label{thm:main}
Let
\[
 \kappa=2\sqrt{2\lb(1/\ctorus)}.
\]
Then, as $N\to\infty$,
\begin{equation}\label{eq:grid-asymptotic}
 \rc(N)\ge N^2\,2^{-(\kappa+o(1))\sqrt{\lb N}}.
\end{equation}
Theorem~\ref{thm:ball-ceiling-main} gives
$\kappa\le 2\sqrt{\lb(4/3)}=1.288468\ldots$, and for every $N\ge2$
the lattice construction in its proof yields the lower bound
\begin{equation}\label{eq:behrend-shape}
 \rc(N)\gg N^2(\lb N)^{1/4}\,2^{-2\sqrt{\lb(4/3)\,\lb N}}.
\end{equation}
Both bounds also hold for $\rc(\Z/N\Z)$.

More generally, let $d\ge2$ and let $G$ be a finite abelian group
generated by at most $d$ elements. The construction for $\csum=\sqrt3/2$
gives the uniform bound
\begin{equation}\label{eq:finite-n}
 \rc(G)\gg |G|^2(\csum)^d\,\frac{\sqrt d}{d+|G|^{2/d}}.
\end{equation}
\end{thm}

Optimizing \eqref{eq:finite-n} for $G=\Z/N\Z$ gives \eqref{eq:behrend-shape}.
The thin annulus in Section~\ref{sec:transference} yields the factor
$(\lb N)^{1/4}$. If $\ctorus>\sqrt3/2$, then \eqref{eq:grid-asymptotic}
is asymptotically stronger than \eqref{eq:behrend-shape}.

\begin{thm}[Shannon capacity of corners]\label{thm:finite-field}
For every prime $p$, the explicit function $\Delta(p)>0$ defined below
gives the lower bound
\begin{equation}\label{eq:strict-capacity}
 \Theta_\angle(p)\ge \csum\,p^2+\Delta(p)
       =\frac{\sqrt3}{2}\,p^2+\Delta(p),
\end{equation}
where for odd primes $p$,
\[
 \Delta(p)=\frac{\sqrt3}{2}\,p^2\sup_{v>0}
 \left[\exp\!\left(4e^{-3\pi^2v}\int_{p/2}^p
    \frac{e^{-t^2/(2v)}}{\sqrt{2\pi v}}\,dt\right)-1\right].
\]
Any single $v>0$ also gives a positive gain. As $p\to\infty$ through
the primes, optimizing the leading term over the one-parameter family
of weights in Appendix~\ref{sec:odd} gives
\begin{equation}\label{eq:large-prime-gain}
 \frac{\Theta_\angle(p)}{p^2}\ge\frac{\sqrt3}{2}
 +\left(\frac{6\sqrt3}{6^{1/4}}+o_p(1)\right)
 \frac{e^{-\pi\sqrt{3/2}\,p}}{\sqrt p}.
\end{equation}
\end{thm}

\begin{toruscor}[Torus constants and prime fields]
\phantomsection\label{eq:capacity-chain}
\begin{gather}
 \frac{\sqrt3}{2}=\csum\le\ctorus, \label{eq:torus-order}\\
 \ctorus\le\liminf_{p\to\infty}\frac{\Theta_\angle(p)}{p^2}.
 \label{eq:prime-liminf}
\end{gather}
\end{toruscor}

\newpage
\subsection*{Conjectures}
The numbering follows
\href{https://github.com/enaslund/shannon-capacity-of-hypergraphs/blob/master/OPEN_PROBLEMS.md\#3-corners}{\emph{Open Problems}, \S 3}.

\begin{conj}[Fixed primes]\label{conj:fixed}
For every prime $p$, we have $\Theta_\angle(p)<p^2$.
\end{conj}

\begin{conj}[Torus constant and large primes]\label{conj:limit}
The limit through primes exists and satisfies
\[
 \lim_{p\to\infty}\frac{\Theta_\angle(p)}{p^2}
   =\ctorus=\frac{\sqrt3}{2}.
\]
\end{conj}

\begin{conj}[Sharp Behrend constant for corners]\label{conj:behrend}
As $N\to\infty$,
\[
 \rc(\Z/N\Z)=N^2\exp\!\left(
  -\bigl(2\sqrt{2\ln(1/\ctorus)}+o(1)\bigr)\sqrt{\ln N}\right).
\]
\end{conj}

The gain in \eqref{eq:large-prime-gain} tends to zero, so it is
consistent with Conjecture~\ref{conj:limit}. Theorem~\ref{thm:main}
gives the lower bound in Conjecture~\ref{conj:behrend} after changing
the base of the logarithms. The matching upper bound is open.

\subsection*{Earlier work}
Behrend's progression-free sets \cite{behrend1946progressions}
give the exponent constant $2\sqrt2$ by restricting $x-y$.
Linial and Shraibman \cite{linial2021corners} improved this constant,
and Green \cite{green2021corners} obtained $2\sqrt{2\lb(4/3)}$.
Hunter \cite{hunter2022torus} gave a torus construction with the
same constant and a factor $(\lb N)^{1/4}$. The improvement here
comes from replacing the interval's $3/4$ by $\sqrt{3/4}$.
Hunter also used Euclidean balls in the triangle removal problem
\cite{hunter2025removal}.

Dylan Strijker independently discovered the improved bounds for
corners. His grid paper \cite[Sections 2 and 4]{strijker2026corners}
gives the same exponent $2\sqrt{\lb(4/3)}$ with a factor $(\lb N)^{-1/4}$
and identifies the sharp exponential rate for lifting sums by
rearrangement. Theorem~\ref{thm:ball-ceiling-main} extends this result to three
distinct lifts and arbitrary dilations $q\ge1$.
His finite-group paper \cite[Theorem 1.1 and Section 4]{strijker2026finite}
gives the lower bound $(\sqrt3/2)m^2$ for the exponential rate over
$\Z/m\Z$ for every $m\ge2$ and discusses the same limitation.

In his \href{https://github.com/dhrstrijker/finite-corners-diamond/blob/e8be3a935a5e402b79e8f91dbe0b87df85e87ef2/paper/main.tex\#L362-L364}{first open problem}
\cite[Section 4]{strijker2026finite}, Strijker asks whether any
construction can beat $2\sqrt3$ for binary corners. Theorem~\ref{thm:finite-field}
answers this question affirmatively, since his $\theta(\F_2)$ is
our $\Theta_\angle(2)$. Appendix~\ref{sec:binary} gives a short
self-contained proof of $\Theta_\angle(2)>3.465$. Dedicated
constructions in the companion Lean~4 bundles reach
$\Theta_\angle(2)>3.53915$ \cite{naslund2026binary} and
$\Theta_\angle(3)>7.79458$ \cite{naslund2026ternary}. Our construction
uses arbitrarily long blocks and does not decide whether
$\rc(\F_2^4)\ge145$ (written $M_2(\F_2^4)$ in \cite{strijker2026finite}),
the four-dimensional test he proposes. All results of this note are
formalized in Lean~4 in the companion repository
(\href{https://github.com/enaslund/shannon-capacity-of-hypergraphs/tree/master/formalizations/corners-torus-and-large-p}{\texttt{formalizations/corners-torus-and-large-p}}).

We use Strijker's observation that one can keep only points isolated
in their lattice cosets. Restricting three radii to a thin annulus
saves a factor of $d$ in the passage to a spherical layer.
Using two nested lattices gives \eqref{eq:finite-n} and answers
the mixed-moduli question in \cite[Section 4]{strijker2026finite}.
For $G=\prod_{i=1}^d\Z/m_i\Z$, the quantity $|G|^{1/d}$ is the
geometric mean of the $m_i$, hence at most $\max_i m_i$.

\subsection*{Proof outline}
The limits in Theorem~\ref{thm:ball-ceiling-main} follow from Fekete's
lemma. Given two sets with dilations $q_1,q_2$, pull back each set and
its lifts by multiplication by the other dilation. This preserves measure
and gives a common dilation $q_1q_2$. Taking products yields
$w_{d+e}\ge w_dw_e$ and $v_{d+e}\ge v_dv_e$.

Sections~\ref{sec:ball-rate} and~\ref{sec:ball-ceiling} determine $\csum$.
Section~\ref{sec:transference} uses the lattice construction to prove
\eqref{eq:behrend-shape} and \eqref{eq:finite-n}. It uses $q=1$ and
gives $\csum\,p^2$ for every prime. Section~\ref{sec:remarks} proves
the bounds in terms of $\ctorus$. In particular, a set satisfying
\eqref{eq:corner-lift} with dilation $q$ transfers to all primes
$p\nmid q$ by \eqref{eq:fixed-p}. This excludes only finitely many
primes for each fixed set, giving \eqref{eq:prime-liminf}.

Appendix~\ref{sec:integer} gives integer formulations of both constants.
Appendices~\ref{sec:binary} and~\ref{sec:odd} prove the strict gain for
binary and odd prime fields, respectively.

\clearpage
\section{The upper bound for lifting sums}\label{sec:ball-rate}

For measurable sets of finite volume in $\R^d$ put
\[
 I(A,B,C)=\iint \ind_A(u)\ind_B(v)\ind_C(u+v)\,du\,dv,\qquad
 \Gamma(A)=\frac{I(A,A,A)}{|A|^2}
\]
when $|A|>0$. Let $B_d$ be the closed unit ball, $\omega_d=|B_d|$, and
$b_d=\Gamma(B_d)$. Thus $b_d$ is the probability that two independent
uniform points in a ball centred at the origin have sum in the ball.
An invertible linear change of variables leaves $\Gamma$ unchanged.

\subsection*{Fundamental domains}
For $q=1$ the image of a lift meets each coset of $\Z^d$ exactly
once. Conversely, such a bounded measurable fundamental domain gives
a lift by taking the representative in it. A fundamental domain has
volume one and a uniform torus point has a uniform representative
there, as one sees by cutting the domain along integer translates of
$[0,1)^d$. For images $A,B,C$ the full set in \eqref{eq:sum-lift}
therefore has measure $I(A,B,C)$. In particular a common domain $K$
gives $\Gamma(K)$.
The same description works on $\R^d/\Lambda$ for any full rank lattice
$\Lambda$ by a linear change of basis, with $I$ divided by
$\covol(\Lambda)^2$.
In particular, if
\[
 \alpha_d=\sup_{\Lambda,K}\Gamma(K)^{1/d}
\]
over lattices of covolume one and their bounded measurable fundamental
domains, then $\alpha_d$ is the supremum of $\mu(S)^{1/d}$ in
\eqref{eq:sum-lift} with $q=1$ and one common lift.
Boundedness costs nothing in the supremum. Replacing a lift outside
a large ball by standard representatives changes the sum probability
by at most the sum of the three exceptional measures.

\subsection*{A two-dimensional example}
The hexagon $K=\{(u,v):|u|,|v|,|u+v|\le1\}$ has area three.
Up to boundary choices it is a fundamental domain for
$\{(i,j)\in\Z^2:i\equiv j\pmod3\}$. Indeed the lattice has covolume
three and its only point in the interior of $2K$ is zero.
For $a,b\ge0$ with $a+b\le1$, the intersection $K\cap(K-(a,b))$
is a rectangle of sides $2-a,2-b$ with two triangles of area $1/2$
removed. Permuting $a,b,-a-b$ and reversing signs gives six sectors
of equal contribution. Hence
\begin{equation}\label{prop:hexagon-triple}
 \Gamma(K)=\frac69\int_0^1\int_0^{1-a}
       \big((2-a)(2-b)-1\big)\,db\,da=\frac7{12}>
             \left(\frac34\right)^2 .
\end{equation}

\subsection*{Comparison with a ball}

\begin{lem}\label{thm:riesz}
For any $A,B,C$ as above,
\begin{equation}\label{eq:three-volumes}
 I(A,B,C)\le b_d\,\big(|A||B||C|\big)^{2/3}.
\end{equation}
\end{lem}
\begin{proof}
By the Riesz rearrangement inequality
\cite{riesz1930inegalite,lieb2001analysis} we can replace the sets
by centred balls of the same volumes. Write $J(r,s,t)$ for the
integral with radii $r,s,t$. It is symmetric, as one sees by writing
the relation as $u+v+w=0$. We claim that replacing any two radii
by their geometric mean can only increase $J$.

For $r\ge s>0$ and a unit vector $e$, differentiation in polar
coordinates gives
\[
 r\,\partial_r J=d\omega_d(rs)^d
      \int_{B_d}\ind_{\{\norm{re+sz}\le t\}}\,dz .
\]
Interchanging $r,s$ gives $s\,\partial_s J$. For $z\in B_d$,
\[
 \norm{re+sz}^2-\norm{se+rz}^2=(r^2-s^2)(1-\norm z^2)\ge0.
\]
Hence $r\,\partial_r J\le s\,\partial_s J$, proving the claim by
moving $r,s$ towards one another at fixed product. Repeatedly
averaging the largest and smallest logarithmic radii makes all three
radii converge to $(rst)^{1/3}$. Continuity and scaling now give
\eqref{eq:three-volumes}. The zero-volume case is immediate.
\end{proof}

\begin{prop}\label{prop:dilations}
For every $d$ we have $v_d\le b_d$, including all dilations $q$.
\end{prop}
\begin{proof}
We explain how to keep the information lost under multiplication by
$q$. Write $D=\{i\in\T^d:qi=0\}$. For a lift $a$ record
\[
     u=a(x)/q,\qquad i=x-u\pmod{\Z^d}\in D.
\]
Let $A_i$ be the set of $u$ recorded with index $i$. On each of
finitely many pieces of the unit cube the map $x\mapsto u$ is a
translation, since $a$ is bounded and $u-x\in q^{-1}\Z^d$.
The pair $(u,i)$ determines $x$, so $\sum_i|A_i|=1$ and the
distribution on each copy of $\R^d$ is Lebesgue measure restricted
to $A_i$. Define $B_j,C_k$ likewise.
In \eqref{eq:sum-lift} both the real vectors and the indices add.
Consequently
\[
 \mu(S)\le\sum_{i,j\in D} I(A_i,B_j,C_{i+j})
 \le b_d \sum_{i,j\in D} (|A_i||B_j||C_{i+j}|)^{2/3}\le b_d .
\]
The last step is H\"older's inequality applied to the cube roots
of $|A_i||B_j|$, $|B_j||C_{i+j}|$, $|C_{i+j}||A_i|$.
Each of these three products sums to one over $i,j$.
\end{proof}

\begin{lem}\label{lem:ball-triple-rate}
For $d\ge2$,
\[
 b_d=3\frac{\omega_{d-1}}{\omega_d}
       \int_{1/2}^1(1-t^2)^{(d-1)/2}\,dt
     \asymp \frac{(3/4)^{d/2}}{\sqrt d}.
\]
\end{lem}
\begin{proof}
Split the triples $u,v,-u-v\in B_d$ according to which vector has
largest norm. The three parts have the same volume and ties are null.
When $u$ is largest, fixing $u$ of length $r$ leaves $v$ in the
intersection of two radius-$r$ balls whose centres are distance $r$
apart. Cutting halfway between the centres gives two equal caps of
total volume
\[
 2r^d\omega_{d-1}\int_{1/2}^1(1-t^2)^{(d-1)/2}\,dt.
\]
Since $\int_{B_d}\norm u^d\,du=\omega_d/2$, the formula follows.
Inserting a factor $t$ in the integral changes it by at most a
factor two and gives $(3/4)^{(d+1)/2}/(d+1)$. Finally
$\omega_{d-1}/\omega_d\asymp\sqrt d$ by Stirling's formula.
\end{proof}

\section{A ball and two random lattices}\label{sec:ball-ceiling}

We need many triples in a ball with two additional properties. Each
of the three vectors should be the unique point of the ball in its
coset, and their squared lengths should be close to one. The first
property gives lifts. The second saves a factor of order $d$ when we
pass to a spherical layer. To handle a finite abelian group $G$ at
the same time, we realize it as a subgroup of the torus whose
nonzero elements stay away from the origin.

\begin{prop}\label{thm:selector-domain-rigorous}
Let $d\ge2$ and let $G$ be a finite abelian group of order $M$
generated by at most $d$ elements. There are lattices
$\Lambda\subseteq\Lambda'$ in $\R^d$ with
\[
 \covol(\Lambda)=8\omega_d,\qquad \Lambda'/\Lambda\simeq G,\qquad
 \min_{0\ne w\in\Lambda'}\norm w>M^{-1/d},
\]
and a measurable set $E\subset B_d$ such that
\begin{enumerate}
\item the quotient map $\pi:\R^d\to\R^d/\Lambda$ is injective on $E$,
\item $e^{-6/d}\le\norm u^2\le1$ for $u\in E$, and
\item $I(E,E,E)\ge \tfrac14\omega_d^2 b_d$.
\end{enumerate}
\end{prop}

\begin{proof}
Let $B=B_d$ and $A=B\setminus e^{-3/d}B$. By
\eqref{eq:three-volumes}, the proportion of ball triples with
$u\in e^{-3/d}B$ is at most $e^{-2}$, and the same holds for $v$
and $u+v$. It follows that
\begin{equation}\label{eq:annulus}
 I(A,A,A)\ge(1-3e^{-2})\,\omega_d^2 b_d
             >\tfrac12\omega_d^2 b_d.
\end{equation}
Choose $\Lambda$ with the invariant probability law on lattices
of covolume $8\omega_d$. Given $\Lambda$, choose $\Lambda'$ uniformly
among the lattices containing $\Lambda$ with quotient $G$.
The list is nonempty by writing $G$ as a product of $d$ cyclic groups,
allowing trivial factors, and dividing the corresponding basis vectors
by their orders. It is finite since $\Lambda'\subseteq M^{-1}\Lambda$.
The group $\mathrm{SL}_d(\R)$ carries each list bijectively to the
list for the transformed lattice. Thus $\Lambda'$ also has the
invariant probability law, now at covolume $8\omega_d/M$.

Siegel's mean value theorem \cite{siegel1945mean} gives, for either
lattice $L$ and every bounded Borel set $W$,
\begin{equation}\label{thm:siegel}
 \E\,\#\big((L\setminus\{0\})\cap W\big)
        =\frac{|W|}{\covol(L)}.
\end{equation}
For each pair counted in \eqref{eq:annulus}, the probability that
$\Lambda$ has a nonzero point in $(B-u)\cup(B-v)\cup(B-u-v)$ is at
most $3/8$. The probability that $\Lambda'$ has a nonzero point in
$M^{-1/d}B$ is at most $1/8$. With probability at least $1/2$ neither
event occurs. Then $u,v,u+v$ are each alone in their coset inside $B$
and $\Lambda'$ has the required minimum length.

When $\Lambda'$ has this minimum length take
\begin{equation}\label{lem:selector-rigorous}
 E=\{u\in A:(u+\Lambda)\cap B=\{u\}\},
\end{equation}
and take $E=\varnothing$ otherwise. These tests are measurable since
one can enumerate the lattice vectors in a basis. Integrating the
preceding probability over the triples in $A$ gives
$\E I(E,E,E)\ge I(A,A,A)/2$. Choose a pair of lattices attaining
at least this mean.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ball-ceiling-main} for sums]
Apply Proposition~\ref{thm:selector-domain-rigorous} with the trivial
group. Complete $E$ to a bounded fundamental domain $K$ by adding the points
of a half-open fundamental parallelepiped whose cosets miss $E$.
This is measurable since $E+\Lambda$ is a countable union of
measurable sets. For a common lift with image $K$ we obtain
\[
 \frac{b_d}{256}\le
 \frac{I(E,E,E)}{(8\omega_d)^2}\le \Gamma(K)\le
                 \alpha_d^d\le v_d\le b_d .
\]
Here we have identified $\R^d/\Lambda$ with $\T^d$ by a lattice basis.
Taking $d$th roots and using Lemma~\ref{lem:ball-triple-rate} gives
\[
    \lim_{d\to\infty}\alpha_d
        =\lim_{d\to\infty}v_d^{1/d}=\frac{\sqrt3}{2}.
\]
Since $v_d^{1/d}$ tends to its supremum, this is also an upper bound
in every dimension. In fact $b_d^{1/d}\le\sqrt3/2$, since rearranging
the product of $k$ copies of $B_d$ gives $b_d^k\le b_{kd}$.
\end{proof}

\section{From the torus to corner-free sets}\label{sec:transference}

Here is the reason for lifting sums. Suppose the three vertices of
a corner belong to $S$ in \eqref{eq:sum-lift}. Applying the equation
to $Q,R$ gives
\begin{equation}\label{lem:no-wrap-parallelogram}
 a(x+h)+b(y)=c(x+y+h)=a(x)+b(y+h).
\end{equation}
Thus $w=a(x+h)-a(x)=b(y+h)-b(y)$ represents $qh$. For
$\Phi(x,y)=a(x)-b(y)$ the three values of $\Phi$ are
$\Phi(P),\Phi(P)+w,\Phi(P)-w$. The same holds under
\eqref{eq:corner-lift} with the standard representatives.
Putting $H=\norm\Phi^2$, we obtain
\begin{equation}\label{lem:shell-small-step}
 H(Q)+H(R)-2H(P)=2\norm w^2 .
\end{equation}
This is the spherical layer argument of Green and Hunter
\cite{green2021corners,hunter2022torus}.

\begin{lem}[A layer with small steps]\label{lem:large-shell-rigorous}
Let $S\subseteq(\T^d)^2$ be measurable and let $a,b:\T^d\to\R^d$ be
measurable maps such that $a(x+h)-a(x)=b(y+h)-b(y)=:w$ whenever
$P,Q,R\in S$. If $H(x,y)=\norm{a(x)-b(y)}^2$ ranges over an interval
of length $L$ on $S$, then for any $\eta>0$ there is a measurable
$P_\eta\subseteq S$ with
\[
  \mu(P_\eta)\ge\frac{\mu(S)}{1+L/\eta^2}
\]
such that every corner in $P_\eta$ has $\norm w<\eta$.
\end{lem}
\begin{proof}
Starting at the lower endpoint, partition the range into half-open
intervals of width $\eta^2$ and keep a largest preimage. The left
side of \eqref{lem:shell-small-step} is strictly less than $2\eta^2$
on that preimage.
\end{proof}

\subsection*{The thin annulus}
Use the set $E$ and the lattices of Proposition~\ref{thm:selector-domain-rigorous}.
Take
\[
  S=\{(\pi u,\pi v):u,v,u+v\in E\}\subseteq(\R^d/\Lambda)^2 .
\]
By injectivity and the proof of Theorem~\ref{thm:ball-ceiling-main},
$\mu(S)\ge b_d/256$. We use the Euclidean norm in these lattice
coordinates, so $w$ represents $h$ modulo $\Lambda$. The identity
\[
 H(\pi u,\pi v)=\norm{u-v}^2
       =2\norm u^2+2\norm v^2-\norm{u+v}^2
\]
puts $H$ in an interval of length at most $5(1-e^{-6/d})\le30/d$.
Thus the same set $S$ gives, for any $\eta>0$, a layer with
\begin{equation}\label{eq:thin-layer}
 \mu(P_\eta)\gg\frac{(3/4)^{d/2}}{\sqrt d\,\big(1+30/(d\eta^2)\big)} .
\end{equation}

\subsection*{Finite groups and grids}
\begin{proof}[Proof of the explicit bounds in Theorem~\ref{thm:main}]
Take $G$ of order $M$ as in Proposition~\ref{thm:selector-domain-rigorous}
and identify it with the subgroup $\Lambda'/\Lambda$ of $\R^d/\Lambda$.
Use the layer \eqref{eq:thin-layer} with $\eta=M^{-1/d}$.
Every representative of a nonzero element of $G$ belongs to
$\Lambda'\setminus\{0\}$ and hence has length greater than $\eta$.
Thus every translate of $G^2$ meets the layer in a corner-free set.
Averaging over uniform translations gives
\begin{equation}\label{thm:finite-parameter-lattice}
 \rc(G)\ge M^2\mu(P_\eta)\gg
             M^2\left(\frac{\sqrt3}{2}\right)^d\frac{\sqrt d}{d+M^{2/d}},
\end{equation}
proving \eqref{eq:finite-n}. Taking $d=n$ gives
$\rc((\Z/m\Z)^n)\gg m^{2n}(\sqrt3/2)^n\sqrt n/(n+m^2)$ for $m,n\ge2$.

For $G=\Z/N\Z$ any $d\ge2$ is available. Put $L=\lb N$ and
$a=\lb(2/\sqrt3)=\tfrac12\lb(4/3)$. Choose $d$ nearest to
$d_*=\sqrt{2L/a}$. Then $N^{2/d}/d\to\infty$ and
\[
 ad+2L/d=2\sqrt{2aL}+a(d-d_*)^2/d .
\]
Thus $\rc(\Z/N\Z)\gg N^2\sqrt d\,2^{-2\sqrt{2aL}}$ with
$\sqrt d\asymp L^{1/4}$. Taking representatives in $[N]^2$ preserves
corner-freeness since every nonzero grid step has magnitude less
than $N$. This proves \eqref{eq:behrend-shape}.
\end{proof}

\begin{cor}\label{cor:nof}
The deterministic three-player number-on-the-forehead communication
cost of Exactly-$N$ \cite{chandra1983multiparty} is at most
$2\sqrt{\lb(4/3)\,\lb N}+O(\log\log N)$ bits.
\end{cor}
\begin{proof}
Uniform random translates of a largest corner-free set in
$(\Z/N\Z)^2$ cover the whole group with positive probability using
$O(N^2\log N/\rc(\Z/N\Z))$ translates, by a union bound.
Assign each pair in $[N]^2$ the colour of the first translate to cover
it. For inputs $x,y,z\in[N]$ the players see the pairs needed to
compute $(N-y-z,y)$, $(x,N-x-z)$ and $(x,y)$ respectively. They
reject if a point lies outside the grid. Otherwise one player sends
a colour and the others each report agreement. The three points
coincide if $x+y+z=N$ and form a corner otherwise, so agreement
decides the problem. Taking the logarithm of the number of colours
gives the bound.
\end{proof}

\section{The corners torus constant and its consequences}\label{sec:remarks}

Up to null sets, \eqref{eq:sum-lift} is equivalent to requiring
$a(x+h)+b(y)=a(x)+b(y+h)$ whenever $Q,R\in S$, even if $P\notin S$.
Indeed, define $c(t)$ as the average of $a(x)+b(t-x)$ over
$\{x:(x,t-x)\in S\}$ whenever this set is measurable of positive
measure. The integrand is constant there. By Fubini, taking the
standard lift elsewhere loses at most a null set of pairs.

Write $\norm t_\infty$ for the largest circle distance to zero among
the coordinates of $t\in\T^n$.

\begin{proof}[Proof of \eqref{eq:torus-order} and completion of Theorem~\ref{thm:ball-ceiling-main}]
We show that allowing arbitrary lifts $a,b$ in \eqref{eq:corner-lift} preserves
$\ctorus$. Suppose that
$a(x+h)-a(x)=b(y+h)-b(y)$ whenever $P,Q,R\in S$. This holds in
particular under \eqref{eq:sum-lift}. Fix $0<\eta<1/2$ and apply
Lemma~\ref{lem:large-shell-rigorous} to $S^k$ in dimension $n=kd$.
If the original height has range of length $L$, the product height
has range of length at most $kL$. We obtain a set of measure at
least $\mu(S)^k/(1+kL/\eta^2)$ on which all corner steps satisfy
$\norm{qh}_\infty<\eta$. This step condition survives translation.
Intersect a uniform translate with
\[
 \big\{(x,y):\rep{qx},\rep{qy}\in[0,1-\eta)^n\big\}.
\]
Some translate retains at least a fraction $(1-\eta)^{2n}$.
The two differences in \eqref{eq:corner-lift} represent the same
$qh$ and have all coordinates of magnitude less than $1-\eta$.
There is only one such lift since $\norm{qh}_\infty<\eta$.
This proves \eqref{eq:corner-lift} on the intersection. Taking
$n$th roots and letting $k\to\infty$, then $\eta\downarrow0$, gives
$\ctorus\ge\mu(S)^{1/d}$. Taking the supremum over sets satisfying
\eqref{eq:sum-lift} gives $\ctorus\ge\csum$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:prime-liminf}]
Fix $S,d,q$ in \eqref{eq:corner-lift} and a prime
$p\nmid q$. On $S^k$ the standard representatives give $0\le H<n$.
Use the layer lemma with $\eta=1/p$. A nonzero step on the
$p$-torsion grid has $\norm{qh}_\infty\ge1/p$, so averaging over
translates as above gives
\begin{equation}\label{eq:fixed-p}
 \rc(\F_p^{kd})\ge p^{2kd}\,\frac{\mu(S)^k}{1+kdp^2}.
\end{equation}
Take $(kd)$th roots and let $k\to\infty$ with $p$ fixed. Since
only finitely many primes divide this $q$, we can take the prime
liminf and then the supremum over $S,d,q$.
\end{proof}

Taking $G=\F_p^n$ and $d=n$
in \eqref{eq:finite-n} and passing to $n$th roots gives
$\Theta_\angle(p)\ge\csum\,p^2=(\sqrt3/2)p^2$ for every prime.
Appendices~\ref{sec:binary} and~\ref{sec:odd} give the positive
gain $\Delta(p)$ in \eqref{eq:strict-capacity}.

\begin{rem}\label{rem:quantifiers}
The order of limits matters. The density bound of Jaber, Liu,
Lovett, Ostuni and Sawhney \cite{jaber2025quasipolynomial} implies
$\rc(\F_p^n)=o(p^{2n})$ at fixed $n$ as $p\to\infty$.
Thus $\rc(\F_p^n)^{1/n}/p^2$ tends to zero in this order.
If we omit the $n$th root, $\rc(\F_p^n)/p^2$ tends to zero for
$n=1$ and to infinity for each fixed $n\ge2$. Indeed, products
and \eqref{eq:behrend-shape} give
$\rc(\F_p^n)\ge\rc(\Z/p\Z)^n\ge p^{2n-o(1)}$.
\end{rem}

\subsection*{The two conditions in dimension one}
Both give maximum measure $3/4$ for $d=1$. For \eqref{eq:corner-lift},
divide the circle by whether $\rep{qx}$ lies in $[0,1/2)$ or
$[1/2,1)$, and denote the four relative densities of $S$ by
$s_{00},s_{01},s_{10},s_{11}$. Choose $P$ uniformly in cell $01$
and put $h=1/(2q)$. Then $Q$ is uniform in cell $11$ and $R$ is
uniform in cell $00$. The lifted steps are $1/2$ and $-1/2$, so at
most two vertices belong to $S$. Thus $s_{01}+s_{11}+s_{00}\le2$,
and $s_{10}\le1$ gives $\mu(S)\le3/4$. For \eqref{eq:sum-lift} use
$v_1\le b_1=3/4$. The set $1/2\le\rep x+\rep y<3/2$ attains both
bounds with $q=1$ and the sum represented in $[1/2,3/2)$.

The conditions can nevertheless differ on a particular set.
Consider the strip
\[
 S=\{(x,y)\in(0,3/4)^2:|x-y|<1/8\}
\]
in the standard square. Both real steps of any corner in $S$ have
magnitude less than $1/4$, so they agree and \eqref{eq:corner-lift}
holds with $q=1$. Suppose \eqref{eq:sum-lift} holds with any $q$.
Choose $m>\max(8,q)$ and set $x_j=1/8+j/(2m)$ for $0\le j\le m$.
Comparing $(x_{j+1},x_j)$ with $(x_j,x_{j+1})$ shows that the
increments of $a$ and $b$ agree. Comparing $(x_{j+1},x_{j-1})$
with $(x_j,x_j)$ shows that successive increments agree. Call their
common value $D$. Since $2x_m=2x_0$ on the circle, the two endpoint
sums give $2mD=0$ in $\R$. But $D\equiv q/(2m)\pmod1$, a
contradiction.

\subsection*{The grid exponent in Theorem~\ref{thm:main}}
\begin{prop}\label{thm:lattice-domain-main}
For the cyclic group we have
\[
 \limsup_{N\to\infty}
 \frac{\lb\big(N^2/\rc(\Z/N\Z)\big)}{\sqrt{\lb N}}
 \le 2\sqrt{2\lb(1/\ctorus)}=\kappa .
\]
\end{prop}
\begin{proof}
Fix $S,d,q$ satisfying \eqref{eq:corner-lift} with
$0<a=\mu(S)^{1/d}<1$. For $n=kd$ take $\eta=N^{-1/n}/4$.
A uniform $\alpha\in\T^n$ has
$\norm{qj\alpha}_\infty<\eta$ for some $1\le j\le N$ with
probability at most $N(2\eta)^n=2^{-n}$. Choose $\alpha$ avoiding
these events.
Apply the layer lemma to $S^k$ and keep $(r,s)\in[N]^2$ when
$(\xi+r\alpha,\zeta+s\alpha)$ belongs to the resulting layer.
The choice of $\alpha$ rules out every nonzero corner step.
Averaging over the shifts $\xi,\zeta$ gives
\[
 \rc(N)\ge\frac{N^2a^n}{1+16nN^{2/n}}.
\]
Take $n$ to be the multiple of $d$ nearest to
$\sqrt{2\lb N/\lb(1/a)}$. Then
\[
 \lb\big(N^2/\rc(N)\big)
 \le n\lb(1/a)+2(\lb N)/n+O(\lb n)
 =2\sqrt{2\lb(1/a)\,\lb N}+o(\sqrt{\lb N}).
\]
For the cyclic bound embed $[\lceil N/2\rceil]^2$ in $(\Z/N\Z)^2$.
Both integer steps lie in $(-N/2,N/2)$, so congruence forces equality.
Halving the side length leaves the leading term unchanged. Take the
limsup for fixed $S,d,q$, then let $a$ approach $\ctorus$ in
\eqref{eq:torus-constant}. This proves \eqref{eq:grid-asymptotic}.
The $o(1)$ term allows the dimension needed to approach the supremum
to grow.
\end{proof}

\begin{problem}[Equivalent form of Conjecture~\ref{conj:limit}]
Can one prove the upper bound
\[
 \limsup_{p\to\infty}\frac{\Theta_\angle(p)}{p^2}
 =\limsup_{p\to\infty}\lim_{n\to\infty}
    \frac{\rc(\F_p^n)^{1/n}}{p^2}\le\frac{\sqrt3}{2}\,?
\]
\end{problem}
By \eqref{eq:torus-order} and \eqref{eq:prime-liminf}, this single
inequality would determine both the prime limit and $\ctorus$. It would also imply
Conjecture~\ref{conj:fixed} for all sufficiently large primes.
Rearrangement bounds sets of pairs for which the sum has a prescribed
lift. It gives no such upper bound on arbitrary corner-free sets.

\appendix
\section{An integer formulation}\label{sec:integer}

There are corresponding distinctions on the integers. Call
$\theta\in\T^n$ generic if its multiples are dense, and write
$\operatorname{dens}(A)=\lim_{M\to\infty}|A\cap[-M,M]^2|/(2M+1)^2$
for asymptotic density in the squares $[-M,M]^2$ (lower density gives
the same theorem). Consider two conditions on a set
$A\subseteq\Z^2$ and a generic $\theta$.
\begin{enumerate}
\item[(i)] There are bounded $f,g,k:\Z\to\R^n$, each representing
$j\theta$ at $j$, with $f(r)+g(s)=k(r+s)$ on $A$.
\item[(ii)] Every corner in $A$ of step $j$ has
$\norm{j\theta}_\infty<\delta$.
\end{enumerate}

\begin{thm}\label{thm:integer}
For each condition take the largest $\lambda\in[0,1]$ such that
for every $0<\delta<\lambda$ and all sufficiently large $n$ there
are $A,\theta$ as above with $\operatorname{dens}(A)\ge
(\lambda-\delta)^n$. For (i) the answer is $\csum$. For (ii)
it is $\ctorus$.
\end{thm}

\subsection*{From the torus to the integers}
For a set $S$ as in \eqref{eq:sum-lift} in dimension $n$, choose
generic $\alpha\in\T^n$. For almost every $\xi,\zeta$ the set
\[
 A=\{(r,s)\in\Z^2:(\xi+r\alpha,\zeta+s\alpha)\in S\}
\]
has density $\mu(S)$ by the pointwise ergodic theorem for the two
independent rotations \cite{lindenstrauss2001pointwise}. Take
$\theta=q\alpha$ and subtract fixed real
representatives of $q\xi,q\zeta$ from the first two lifts and their
sum from the third. This gives (i), and $v_n^{1/n}\to\csum$.
For \eqref{eq:corner-lift} take $n=kd+s$ with $0\le s<d$ and use
$S^k$ with $s$ extra coordinate pairs restricted by
$\rep{qx_i},\rep{qy_i}<1/2$. Their two real steps lie in
$(-1/2,1/2)$ and hence agree. Use the layer of width $\delta^2$
before pulling back. We obtain (ii) with density at least
$\mu(S)^k4^{-s}/(1+n/\delta^2)$, whose $n$th root tends to
$\mu(S)^{1/d}$.

\subsection*{Transferring three colourings}
The reverse direction will use the following fact about the three
arguments $r,s,r+s$. It allows us to remember where each colour
occurs on the torus.

\begin{lem}\label{lem:colours}
Let $C_j$ be finite cyclic groups and $\pi_j:C_j\to\T^n$ homomorphisms
whose uniform image measures converge weakly to Haar measure.
Colour three copies of $C_j$ from fixed finite palettes. Each colour
has a prescribed closed subset of $\T^n$ containing the images of
all points of that colour. Fix a list of allowed colour triples.
Suppose at least a proportion $b$ of pairs $r,s\in C_j$ have allowed
colours at $r,s,r+s$.

For every $\varepsilon>0$ there are measurable colourings of three
copies of $\T^n$ with allowed proportion at least $b-\varepsilon$
at $x,y,x+y$. The prescribed sets now contain the respective phases
\[
       \xi+qx,\qquad \zeta+qy,\qquad \xi+\zeta+q(x+y)
\]
for some $\xi,\zeta\in\T^n$ and integer $q\ge1$. We may leave points
uncoloured, in which case all triples through them are disallowed.
\end{lem}
\begin{proof}
Use normalized Fourier coefficients. For each $j$, append to $\pi_j$
all characters of $C_j$ at which any colour indicator has coefficient
of magnitude greater than $\tau>0$. Parseval bounds their number in
terms of $\tau$ and the palettes. Padding with zeros gives maps into
one fixed torus. Pass to a subsequence on which the image measures
of uniform measure and of each colour restriction converge weakly.

The limiting uniform measure is Haar on a closed subgroup $H$.
Indeed at each frequency the Fourier coefficients of the finite
image measures are zeros or ones and converge, so they stabilize.
The frequencies with limiting coefficient one form a
subgroup of the character group, and its annihilator has precisely
this Haar measure. The coordinate projection $\pi:H\to\T^n$ is onto
by hypothesis. The limiting colour measures have Borel densities in $[0,1]$
summing to one almost everywhere in each palette. We take them
to vanish off the preimages of their prescribed closed sets.

For any three indicators $f,g,h$ the proportion of their triple is
\[
 \E_{r,s}f(r)g(s)h(r+s)
   =\sum_\chi \widehat f(\chi)\widehat g(\chi)
                               \overline{\widehat h(\chi)}.
\]
The same formula applies to the three limiting densities on $H$.
In either sum the contribution outside the appended characters is
at most $\tau$ in absolute value by Cauchy--Schwarz and Parseval.
To see this on $H$, extend a character to the ambient torus
by Smith normal form.
If it differs on $H$ from all appended coordinates, it eventually
differs from each on the finite images, by the zero-one property
above. Its limiting coefficient is therefore at most $\tau$ in
magnitude. The same property makes coincidences among appended
characters stabilize, and their coefficients converge by weak
convergence. Summing over the allowed triples and taking $\tau$
small gives an allowed proportion at least $b-\varepsilon$ on $H$,
with the densities used as colour probabilities.

The identity component $H^0$ is a torus and still maps onto $\T^n$,
since $H/H^0$ is finite. Clearing denominators in a rational right
inverse of the integer matrix of $\pi|_{H^0}$ gives a homomorphism
$L:\T^n\to H^0$ with $\pi L=qI_n$. Pull back the three palettes
along $u+Lx,v+Ly,u+v+L(x+y)$ for independent uniform $u,v\in H$.
Use one independent uniform number in $[0,1)$ per palette to sample
from its cumulative probabilities, leaving exceptional null sets
uncoloured. For each fixed pair the first two arguments are
independent uniform points of $H$ and the third is their sum.
Averaging gives the assertion with $\xi=\pi u,\zeta=\pi v$.
\end{proof}

\subsection*{From the integers to the torus}
Suppose $A$ has density $b>0$. Choose integers $m\to\infty$ with
$\norm{m\theta}_\infty\to0$. On $C=\Z/m\Z$ use the homomorphism
$\pi_m(j)=j\theta_m$, where $m\theta_m=0$ and
$\norm{\theta_m-\theta}_\infty=o(1/m)$. Its uniform images tend to
Haar measure, since every fixed nontrivial character is nontrivial
there eventually by genericity. Keep the pairs of $A$ with
$|r|,|s|\le\lfloor(m-1)/4\rfloor$. Their proportion in $C^2$ is
$b/4+o(1)$, and $r,s,r+s$ all have unambiguous integer representatives.

For (i), colour the three arguments by the boxes of a finite mesh
containing $f(r),g(s),k(r+s)$, with side length $\rho<1/20$.
Make unused points a separate colour. Allow triples realized by a
kept pair. After passing to a subsequence the list is fixed.
Prescribe the closed boxes enlarged by $\rho$ on each side
and projected modulo one, which accommodates $\theta_m-\theta$.
The unused colour has no restrictions and occurs in no allowed triple.
Passing to sufficiently large $m$ to absorb the $o(1)$ slack and applying
Lemma~\ref{lem:colours}, lift each shifted phase into its
enlarged real box. On an allowed triple the first two lifts minus
the third give an integer vector of sup norm at most $9\rho<1$,
by comparison with a realizing pair. Hence they add exactly.
Subtract the shifts as before, filling unused lifts arbitrarily.
Thus $v_n\ge b/4$ on letting $\varepsilon\downarrow0$.

For (ii), make a tripartite graph on three copies of $C$. Each kept
pair contributes the triangle $(r,s,r+s)$, and these triangles are
edge-disjoint. Any graph triangle $(r,s,t)$ gives a possibly trivial
corner
\[
       (r,s),\quad(t-s,s),\quad(r,t-r)\in A,
\]
so $\norm{\pi_m(t-r-s)}_\infty\le\delta+o(1)$. Here all three
arguments use the integer representatives just specified.

Partition each part by boxes of phase diameter at most $\rho$.
Refine by Szemer\'edi's regularity lemma \cite{szemeredi1978regular}
and delete edges meeting exceptional vertices, edges in irregular
pairs and edges in pairs of density less than $3\varepsilon$.
This uses boundedly many cells for fixed
$n,\rho,\varepsilon$ and deletes $O(\varepsilon m^2)$ edges.
Every triangle of surviving cell pairs contains an original triangle.
Indeed in its first cell all but a $2\varepsilon$ fraction of vertices
have relative degree at least $2\varepsilon$ to both other cells,
and regularity gives an edge between the two neighbourhoods.

Colour vertices by their regularity cells, assigning exceptional
vertices an unrestricted unused colour that occurs in no allowed
triple, and allow all triangles of surviving cell pairs.
By edge-disjointness the allowed proportion is at least
$b/4-O(\varepsilon)-o(1)$. Pass to a subsequence
fixing the cell graph and phase boxes (and sufficiently large $m$ to
absorb the $o(1)$ slack). On every allowed triple
of closed boxes the third phase minus the first two has norm at
most $\delta+3\rho$, by comparison with an original triangle.
Apply Lemma~\ref{lem:colours} and let $S$ consist of the allowed
pairs. For a corner in $S$, the cells at $x,y,x+y+h$ form a triangle.
The edges joining the first two, the first and third, and the last two
come from $P,R,Q$, respectively. Cancelling the
shifts gives $\norm{qh}_\infty\le\delta+3\rho$.

For $\delta+3\rho<1/2$ use the translated cube restriction in the
proof of \eqref{eq:torus-order} (uniqueness on $[0,1-\eta)^n$ also
holds for the non-strict bound $\norm{qh}_\infty\le\eta<1/2$, since
differences in $[0,1-\eta)$ have magnitude strictly less than $1-\eta$).
Sending $\varepsilon,\rho$
to zero gives $\ctorus\ge (1-\delta)^2(b/4)^{1/n}$.
In both (i) and (ii), taking $b\ge(\lambda-\delta)^n$ and letting
$n\to\infty$, then $\delta\downarrow0$, gives the reverse inequality
in Theorem~\ref{thm:integer}.

\clearpage
\section{Binary corners}\label{sec:binary}

We prove $\Theta_\angle(2)>3.465$ by a short version of the
label recycling argument in \cite{naslund2026binary}. We encode
a row and a column in one block, then use the next block to check
their colour. This lets us read a corner in two directions.

\subsection*{Six rows and five columns}
Number the rows and columns from zero. Write $h(i)\in\F_2^2$ for
the last two binary digits of $i$. Colour cell $(u,v)$ by
$K_{uv}=h(u)+h(v)$, identifying bit pairs with $0,1,2,3$.
Here are the counts $C$, colours $K$ and deletion rounds $D$.
Dots mark unused cells.
\[
 C=\begin{pmatrix}
 7&\cdot&15&\cdot&\cdot\\
 6&10&\cdot&\cdot&\cdot\\
 \cdot&22&26&\cdot&4\\
 29&49&56&34&\cdot\\
 \cdot&12&\cdot&8&\cdot\\
 \cdot&\cdot&19&11&3
 \end{pmatrix}
 \quad
 K=\begin{pmatrix}
 0&\cdot&2&\cdot&\cdot\\
 1&0&\cdot&\cdot&\cdot\\
 \cdot&3&0&\cdot&2\\
 3&2&1&0&\cdot\\
 \cdot&1&\cdot&3&\cdot\\
 \cdot&\cdot&3&2&1
 \end{pmatrix}
 \quad
 D=\begin{pmatrix}
 1&\cdot&2&\cdot&\cdot\\
 2&3&\cdot&\cdot&\cdot\\
 \cdot&4&4&\cdot&1\\
 3&4&4&3&\cdot\\
 \cdot&2&\cdot&1&\cdot\\
 \cdot&\cdot&3&2&2
 \end{pmatrix}.
\]
Let $P,Q,R$ be words in the 16 occupied cells, with each cell
occurring the same number of times in all three words.
Suppose $P,R$ agree in their rows,
$P,Q$ in their columns and $Q,R$ in their colours, position by
position. Then $P=Q=R$. Indeed, no colour repeats in a row or
column. In round $j$, ignore cells with $D<j$. For each cell with
$D=j$ the other colours in its row and the other colours in its
column are disjoint, as one checks from the tables. For instance,
at $(0,0)$ these sets are $\{2\}$ and $\{1,3\}$ in the first round.
Thus wherever $P$ uses a cell of round $j$, all three words agree.
Equal counts exhaust all occurrences of these cells in $Q,R$ too.
Delete these positions and repeat for $j=1,2,3,4$.

\subsection*{Encoding successive blocks}
Let $(U,V)$ have law $C/m$ with $m=311$. Write $\mathcal H$ for
entropy with natural logarithms. We have
\[
 \max\{\mathcal H(U),\mathcal H(V)\}<\log 4,\qquad
 \mathcal H(U,V)>2\log(3.465).
\]
Indeed, let $F(B)$ be the product of $t^t$ over the positive entries
$t$ of $B$. For the row and column sums $r=(22,16,52,168,20,33)$
and $c=(42,93,116,53,7)$ these are the integer comparisons
\[
 4^m\min\{F(r),F(c)\}>m^m,\qquad
 (200^2m)^m>693^{2m}F(C).
\]
For $m\mid s$ let $\mathcal W_s$ consist of the words in which
cell $(u,v)$ occurs $sC_{uv}/m$ times. By the multinomial formula
$|\mathcal W_s|=\exp(s\mathcal H(U,V)+o(s))$. There are at most
$\exp(s\mathcal H(U))<4^s$ row words and similarly for columns.
Choose injections $A,B$ of the row and column words, respectively,
into $(\F_2^2)^s$. Apply $h$ to words coordinatewise.

Choose $L$ words $(u_j,v_j)\in\mathcal W_s$ independently and
form a point $(x,y)$ in $(\F_2^{2s(L+1)})^2$ with blocks
\[
 \begin{aligned}
 x&=\big(A(u_1),\,h(u_1)+A(u_2),\,\ldots,\,h(u_{L-1})+A(u_L),\,h(u_L)\big),\\
 y&=\big(B(v_1),\,h(v_1)+B(v_2),\,\ldots,\,h(v_{L-1})+B(v_L),\,h(v_L)\big).
 \end{aligned}
\]
Reading forwards recovers all row words from $x$ and all column
words from $y$, proving injectivity. In a corner $P,Q,R$ this
gives the row and column agreements above for every $j$. Now read
backwards. Equality of $x+y$ for $Q,R$ gives the colour agreement
at $j=L$, so all three last words coincide. Subtracting their common
$A(u_L)+B(v_L)$ from the preceding sum block gives the colour
agreement at $j=L-1$. Continuing gives $P=Q=R$. Thus
$\rc(\F_2^{2s(L+1)})\ge|\mathcal W_s|^L$. Letting $L\to\infty$
and then $s\to\infty$ proves
\[
 \Theta_\angle(2)\ge\exp\big(\mathcal H(U,V)/2\big)>
 \frac{693}{200}=3.465.
\]
This proves \eqref{eq:strict-capacity} for $p=2$ with $\Delta(2)=3.465-2\sqrt3>0$.

\section{A strict inequality for fixed odd primes}\label{sec:odd}

We adapt the two-stage construction for ternary corners
\cite{naslund2026ternary}. A residue of one coordinate gives
information about the lift of another. We use it first to obtain the
gain $\Delta(p)$ for every odd prime, then to prove the stronger
asymptotic bound \eqref{eq:large-prime-gain}. We use natural logarithms.

\begin{prop}\label{prop:strict}
For every odd prime $p$ and $v>0$, writing
$f_v(t)=(2\pi v)^{-1/2}\exp(-t^2/(2v))$, we have
\[
 \log\frac{2\Theta_\angle(p)}{\sqrt3\,p^2}
       \ge 4e^{-3\pi^2v}\int_{p/2}^p f_v(t)\,dt>0 .
\]
\end{prop}

Exponentiating, subtracting $(\sqrt3/2)p^2$ from the resulting
bound for $\Theta_\angle(p)$, and taking the supremum over $v>0$
gives \eqref{eq:strict-capacity}. Each $v>0$ gives a positive gain.

\subsection*{Two successive choices of labels}
Represent a point by $(x,y,-x-y)$. Three such points $P,Q,R$ form
a possibly trivial corner exactly when
$P_1=R_1$, $P_2=Q_2$ and $Q_3=R_3$. Call these the three matches.

\begin{lem}\label{lem:two-stages}
Let $T=(T_1,T_2,T_3)$ be a random triple in $(\Z^k)^3$ with
$T_1+T_2+T_3=0$ and finite entropy. Write $X_i=T_i\bmod p$.
Assign to each triple $T$ three integer labels $L=(L_1,L_2,L_3)$
summing to zero. Then
\begin{equation}\label{eq:two-stages}
 k\log\Theta_\angle(p)\ge \mathcal H(T)
 -2\max_i\mathcal H(L_i\mid X_i)
 -2\max_i\mathcal H(T_i\mid X_i,L).
\end{equation}
\end{lem}

\begin{proof}
First take a finitely supported rational law. For large multiples $m$
of its denominator, list all words of length $m$ with this empirical
distribution. Their number is $\exp(m\mathcal H(T)+o(m))$ by the
multinomial formula. Denote the two maximum conditional entropies
by $a,b$. Over a fixed $X_i$-word there are at most $e^{ma}$ possible
$L_i$-words, by applying the multinomial bound separately on each
symbol. Likewise, fixing an $X_i$-word and the full $L$-word leaves
at most $e^{mb}$ possible $T_i$-words.

For the first lists choose one random linear map on label words
over a fixed prime field large enough to distinguish the individual
integer symbols. Choose its target size $D$ to be the smallest power
of that prime at least $6e^{ma}$. Two distinct words agree under
the map with probability $1/D$. For each candidate, discard it if
any of its three labels collides with a different word on its list.
A union bound shows that some map keeps at least half the candidates.
Fix the three images, losing at most a factor $D^2$ since they sum
to zero. Now agreement on $X_i$ forces agreement on $L_i$.
Repeat on the second lists with the vector words $T_i$ and $b$ in
place of $a$. Agreement on $X_i$ and the full $L$ now forces agreement
on $T_i$. The combined loss is at most $\exp(2m(a+b)+O(1))$.

If three surviving words have the three matches on $X$, they have
them on $L$. For integer labels of sum zero, the matches give a
corner on the first two labels. All words have the same empirical
distribution, hence the same squared norm of the difference of these
two label words. By \eqref{lem:shell-small-step} the step vanishes.
Thus all three $L$-words coincide. The same argument on $T$ gives
three identical candidates. This also rules out duplicate projections
by allowing a repeated candidate. We have proved
\[
  \rc(\F_p^{km})\ge\exp\big(m(\mathcal H(T)-2a-2b)+o(m)\big),
\]
which gives \eqref{eq:two-stages}. Approximate finite laws by rational
ones, then truncate countable laws. All entropies converge since every
variable is a function of $T$ and $\mathcal H(T)<\infty$.
\end{proof}

\subsection*{Using many coprime moduli}
For each prime $\ell\ne p$, choose a permutation-invariant law
of finite entropy on integer triples $W=(W_1,W_2,W_3)$ of sum zero.
Write
\[
 X_i=W_i\bmod p,\qquad A_i=W_i\bmod\ell,\qquad U_i=W_i\bmod p\ell .
\]
Use independent triples for $k$ distinct primes $\ell$ as the
coordinates of $T$ in Lemma~\ref{lem:two-stages}. By the Chinese
remainder theorem encode the $k$ residues on each of axes one and two
as a single integer $L_i$ between zero and the product of the primes
minus one. Put $L_3=-L_1-L_2$. It encodes the third residues with
at most two possible lifts per residue vector. Thus the first maximum
in \eqref{eq:two-stages} is at most $\sum_\ell\mathcal H(A_1\mid X_1)
+\log 2$, and the second is at most
$\sum_\ell\mathcal H(W_1\mid U_1,A_2)$ by symmetry and independence.
Since $U_1$ is equivalent to $(A_1,X_1)$, we have
$\mathcal H(A_1\mid X_1)=\mathcal H(U_1)-\mathcal H(X_1)$. Putting
\[
 C_\ell=\mathcal H(U_1)+\mathcal H(W_1\mid U_1,A_2),
\]
the total lower bound in \eqref{eq:two-stages} before dividing by $k$ is
\begin{multline*}
 \sum_\ell\Bigl[\mathcal H(W_1,W_2)
   -2\bigl(\mathcal H(U_1)-\mathcal H(X_1)\bigr)
   -2\mathcal H(W_1\mid U_1,A_2)\Bigr]-2\log 2\\
 =\sum_\ell\bigl(\mathcal H(W_1,W_2)+2\mathcal H(X_1)-2C_\ell\bigr)-2\log 2.
\end{multline*}
Packing all $k$ residues into one integer means the carry cost $2\log 2$
is paid once rather than once per prime. Taking all primes sufficiently
large and then letting $k\to\infty$ removes the term $2\log 2/k$ and gives
\begin{equation}\label{eq:residue-cost}
 \log\Theta_\angle(p)\ge\liminf_{\ell\to\infty}
 \big(\mathcal H(W_1,W_2)+2\mathcal H(X_1)-2C_\ell\big).
\end{equation}
The saving comes from knowing $A_2$ when choosing a lift of $U_1$.

\subsection*{Weighting the lifts}
Let $G$ be the centred Gaussian law on $T_1+T_2+T_3=0$ with
variances $v$ and pairwise covariance $-v/2$. Its density is
\[
 dG=\frac{2}{\sqrt3}\prod_{i=1}^3 f_v(t_i)^{2/3}\,dt_1\,dt_2,\qquad
 t_3=-t_1-t_2.
\]
Write $u_i=T_i\bmod p\in[0,p)$ and $a_i=T_i\bmod1\in\T$.
We will weight a lift $T_i$ using $a_j$ for $j\ne i$.

\begin{lem}\label{lem:trial-weights}
Let $r:\R\times\T\to(0,\infty)$ be bounded above and away from zero
and continuous except possibly where $t\in p\Z$. Suppose
$r(t,a)=r(t,-t-a)$ and, for all $u\in[0,p)$ and $a\in\T$,
\begin{equation}\label{eq:normalise-lifts}
 \sum_{t\in u+p\Z} f_v(t)r(t,a)=\sum_{t\in u+p\Z} f_v(t).
\end{equation}
Then, writing $r_i=r(T_i,a_j)$ for either $j\ne i$, we have
\begin{equation}\label{eq:trial-weights}
 \frac{2\Theta_\angle(p)}{\sqrt3\,p^2}
 \ge \E_G\prod_{i=1}^3 r_i^{2/3}.
\end{equation}
\end{lem}

\begin{proof}
Put $g_\ell(w)=f_v(w/\ell)/\sum_{z\in\Z}f_v(z/\ell)$.
On integer triples of sum zero take the symmetric law
\[
 \Pr(W=w)=N_\ell^{-1}\prod_{i=1}^3
 \big[g_\ell(w_i)r(w_i/\ell,w_j/\ell\bmod1)\big]^{2/3},
\]
where each $j\ne i$ can be chosen either way by the reflection
symmetry. Write $B_i$ for the corresponding bracket at $W$.
For each fixed $A_j$, the sum of $B_i$ over $W_i$ in a given class
$U_i$ equals the $g_\ell$-mass of that class by
\eqref{eq:normalise-lifts}. Use these masses as trial probabilities
for $U_i$, and divide $B_i$ by the mass of its class to get trial
probabilities for $W_i$ given $U_i,A_j$. Entropy is at most cross
entropy, so the two bounds add to $C_\ell\le-\E\log B_i$.
Consequently
\[
 \mathcal H(W_1,W_2)-2C_\ell
 \ge \mathcal H(W_1,W_2)+\tfrac23\sum_i\E\log B_i=\log N_\ell .
\]
Since $\sum_z f_v(z/\ell)\sim\ell$, Riemann sums give
$N_\ell\to(\sqrt3/2)\,\E_G\prod_i r_i^{2/3}$. Restricting $w_1$ to
any one class modulo $p$ gives $1/p$ times the same limit, so
$\mathcal H(X_1)\to\log p$. The integrands are piecewise continuous
with Gaussian tails for fixed $p,v$. Apply \eqref{eq:residue-cost}.
\end{proof}

\subsection*{The parity of a lift}
All expectations below are under $G$. Set
\[
 S_i=(-1)^{(T_i-u_i)/p},\qquad m(u_i)=\E[S_i\mid u_i],\qquad
 Z_i=\cos(2\pi a_j+\pi u_i)\quad(j\ne i).
\]
The two choices of $j$ give the same cosine. Given $T_i$, the
variable $T_j$ is Gaussian with mean $-T_i/2$ and variance $3v/4$.
Since $p$ is odd, its Fourier transform gives, with $b=e^{-3\pi^2v/2}$,
\begin{equation}\label{eq:parity-moments}
 \E[Z_i\mid T_i]=bS_i,\qquad
 \E[Z_i^2\mid T_i]=(1+b^4)/2.
\end{equation}
Thus $a_j$ gives information about the parity of the lift even
after $u_i$ is known. Put $V=\E[(S_i-m(u_i))^2]$. Keeping just the
lifts $u,u-p$ and minimizing their two weighted squares over the
common value of $m(u)$ gives
\begin{equation}\label{eq:parity-overlap}
 V\ge 4\int_0^p\frac{f_v(u)f_v(u-p)}{f_v(u)+f_v(u-p)}\,du
 \ge 4\int_{p/2}^p f_v(u)\,du>0.
\end{equation}
The second inequality uses symmetry about $u=p/2$ and
$st/(s+t)\ge\min(s,t)/2$.

\begin{proof}[Proof of Proposition~\ref{prop:strict}]
Take $r_i$ to be the ratio of the conditional densities of $a_j$
given $T_i$ and given $u_i$, evaluated at $a_j$. The denominator
averages the numerator over the possible lifts with weights
proportional to $f_v$, giving \eqref{eq:normalise-lifts}. These
densities are sums or mixtures of translates of the same positive
continuous wrapped Gaussian density. They are bounded above and
away from zero, and reflection about $-T_i/2$ preserves both since
all lifts agree modulo one. By \eqref{eq:trial-weights}, Jensen's
inequality and Pinsker's inequality for the two conditional laws
with test function $Z_i\in[-1,1]$,
\[
 \log\frac{2\Theta_\angle(p)}{\sqrt3\,p^2}\ge 2\E\log r_i
 \ge \E\big[(\E[Z_i\mid T_i]-\E[Z_i\mid u_i])^2\big]=b^2 V .
\]
Now use \eqref{eq:parity-overlap}.
\end{proof}

\subsection*{The size of the gain}
To prove \eqref{eq:large-prime-gain}, take $v=p/(2\pi\sqrt6)$.
For a fixed $t>0$ consider the weights
\[
 D_i=(S_i-m(u_i))Z_i,\qquad r_i=1+\lambda D_i,\qquad \lambda=tb .
\]
For fixed $u_i,a_j$ the weighted mean of $S_i$ over the lifts is
$m(u_i)$, so \eqref{eq:normalise-lifts} holds. The weights satisfy
the reflection symmetry and are positive for large $p$ since
$|D_i|\le2$. By \eqref{eq:parity-moments},
\[
 \E D_i=b V,\qquad \E D_i^2=\tfrac12(1+b^4)V .
\]
The substitution $x=p(u-p/2)/(2v)$ in \eqref{eq:parity-overlap} gives
\begin{equation}\label{eq:overlap-asymptotic}
 V\ge \frac{4\sqrt v}{p\sqrt{2\pi}} e^{-p^2/(8v)}
 \int_{-p^2/(4v)}^{p^2/(4v)}\frac{e^{-2vx^2/p^2}}{\cosh x}\,dx
 =\left(\frac{2}{6^{1/4}}+o_p(1)\right)
 \frac{e^{-p^2/(8v)}}{\sqrt p},
\end{equation}
since the integral tends to $\int_\R dx/\cosh x=\pi$.

For $i\ne j$ we claim that $\E|D_iD_j|=o(V)$. Draw $T_i'$ afresh
given $u_i$, with corresponding sign $S_i'$. Then
$|D_i|\le 2\Pr(S_i'\ne S_i\mid T_i)$. If $|T_i|<0.45p$, a different sign requires $|T_i'|>0.55p$. Using
$|D_j|\le 2$ and averaging over $u_i$, the event $|T_i|<0.45p$
contributes at most $4\Pr(|T_i'|>0.55p)=4\Pr(|T_i|>0.55p)$, and
similarly for $j$. If both $|T_i|,|T_j|\ge0.45p$, one of
$|T_i\pm T_j|$ is at least $0.9p$. Both sums and differences have
variance at most $3v$. The Gaussian tail bound therefore gives
\[
 \E|D_iD_j|\ll e^{-0.55^2p^2/(2v)}+e^{-0.9^2p^2/(6v)}=o(V)
\]
by \eqref{eq:overlap-asymptotic}, since both exponents have
coefficient greater than $1/8$.

Use $(1+x)^{2/3}=1+\tfrac23x-\tfrac19x^2+O(|x|^3)$ in
\eqref{eq:trial-weights}. The mixed quadratic terms are
$o(\lambda^2 V)$ in expectation, and the remainder is bounded by
$O(\lambda^3\sum_i D_i^2)$. Since $\lambda=tb$ and $b\to0$, we get
\[
 \frac{2\Theta_\angle(p)}{\sqrt3\,p^2}
 \ge 1+\left(2t-\frac{t^2}{6}+o_p(1)\right)b^2 V .
\]
Since $2t-t^2/6=6-(t-6)^2/6$, the leading coefficient is largest
at $t=6$, giving $\lambda=6b$.
Substituting \eqref{eq:overlap-asymptotic} and
$3\pi^2v+p^2/(8v)=\pi\sqrt{3/2}\,p$ proves
\eqref{eq:large-prime-gain} and completes Theorem~\ref{thm:finite-field}.


\begin{thebibliography}{99}

\bibitem{behrend1946progressions}
F.~A. Behrend, \emph{On sets of integers which contain no three terms
in arithmetical progression}, Proc. Nat. Acad. Sci. U.S.A. \textbf{32}
(1946), 331--332.

\bibitem{chandra1983multiparty}
A.~K. Chandra, M.~L. Furst and R.~J. Lipton, \emph{Multi-party protocols},
STOC (1983), 94--99.

\bibitem{christandl2022degenerations}
M. Christandl, O. Fawzi, H. Ta and J. Zuiddam,
\emph{Larger corner-free sets from combinatorial degenerations},
ITCS (2022), Paper 48, \arxiv{2111.08262}.

\bibitem{green2021corners}
B. Green, \emph{Lower bounds for corner-free sets},
New Zealand J. Math. \textbf{51} (2021), 1--2, \arxiv{2102.11702}.

\bibitem{hunter2022torus}
Z. Hunter, \emph{Corner-free sets via the torus} (2022),
\arxiv{2209.10012}.

\bibitem{hunter2025removal}
Z. Hunter, \emph{An improved construction for the triangle removal
lemma} (2025), \arxiv{2507.05231}.

\bibitem{jaber2025quasipolynomial}
M. Jaber, Y.~P. Liu, S. Lovett, A. Ostuni and M. Sawhney,
\emph{Quasipolynomial bounds for the corners theorem} (2025),
\arxiv{2504.07006}.

\bibitem{lieb2001analysis}
E.~H. Lieb and M. Loss, \emph{Analysis}, 2nd ed., Graduate Studies
in Mathematics \textbf{14}, AMS, 2001, Theorem 3.7.

\bibitem{lindenstrauss2001pointwise}
E. Lindenstrauss, \emph{Pointwise theorems for amenable groups},
Invent. Math. \textbf{146} (2001), 259--295.

\bibitem{linial2021corners}
N. Linial and A. Shraibman, \emph{Larger corner-free sets from better
NOF Exactly-$N$ protocols}, Discrete Anal. (2021), Paper 19,
\arxiv{2102.00421}.

\bibitem{naslund2026binary}
E. Naslund, \emph{Corners in $\F_2^n\times\F_2^n$},
companion Lean~4 formalization in \emph{Shannon capacity of hypergraphs}
(\href{https://github.com/enaslund/shannon-capacity-of-hypergraphs/tree/master/formalizations/f2-corners}{\texttt{formalizations/f2-corners}}),
2026--2027.

\bibitem{naslund2026ternary}
E. Naslund, \emph{Corners in $\F_3^n\times\F_3^n$},
companion Lean~4 formalization in \emph{Shannon capacity of hypergraphs}
(\href{https://github.com/enaslund/shannon-capacity-of-hypergraphs/tree/master/formalizations/f3-corners}{\texttt{formalizations/f3-corners}}),
2026--2027.

\bibitem{naslund2027torus}
E. Naslund, \emph{Torus capacity for three-term arithmetic progressions}
(2027), companion note in \emph{Shannon capacity of hypergraphs}
(\href{https://github.com/enaslund/shannon-capacity-of-hypergraphs/blob/master/notes/torus-capacity.md}{\texttt{notes/torus-capacity.md}}).
See also \href{https://github.com/teorth/optimizationproblems/issues/1732}
{Optimization Problems, issue 1732}.

\bibitem{riesz1930inegalite}
F. Riesz, \emph{Sur une in\'egalit\'e int\'egrale},
J. London Math. Soc. \textbf{5} (1930), 162--168.

\bibitem{siegel1945mean}
C.~L. Siegel, \emph{A mean value theorem in geometry of numbers},
Ann. of Math. (2) \textbf{46} (1945), 340--347.

\bibitem{strijker2026corners}
D. Strijker, \emph{A $\sqrt2$ improvement in the lower bound for
corner-free sets in $[N]^2$} (2026),
\href{https://github.com/dhrstrijker/corners-diamond/blob/main/paper/main.tex}
{\texttt{corners-diamond}},
\href{https://doi.org/10.5281/zenodo.24733795}{doi:10.5281/zenodo.24733795}.

\bibitem{strijker2026finite}
D. Strijker, \emph{Corner-free sets in finite abelian groups beyond
FunSearch: elementary lattice transfer and Lean~4 verification} (2026),
\href{https://github.com/dhrstrijker/finite-corners-diamond/blob/main/paper/main.tex}
{\texttt{finite-corners-diamond}},
\href{https://doi.org/10.5281/zenodo.24733799}{doi:10.5281/zenodo.24733799}.

\bibitem{szemeredi1978regular}
E. Szemer\'edi, \emph{Regular partitions of graphs},
Probl\`emes combinatoires et th\'eorie des graphes,
Colloq. Internat. CNRS \textbf{260} (1978), 399--401.
\end{thebibliography}
\end{document}